\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Explicit Deeply Critical Oriented Cliques of Orders 12 and 8k+4: Independent Construction and Lean 4 Verification},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05C15, 05C20, 05C25},
  pdfkeywords={oriented colouring, oriented chromatic number, deeply critical oriented clique, Cayley digraph, dicyclic group, counterexample, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\chio}{\chi_o}
\newcommand{\lean}[1]{\path{#1}}
\newcommand{\Dic}{\mathrm{Dic}}
\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{all_claims}{8}{%
  \ifstrequal{#1}{arcs_checked}{2096}{%
  \ifstrequal{#1}{compared_claims}{4}{%
  \ifstrequal{#1}{dc_adj_pairs}{24}{%
  \ifstrequal{#1}{dc_arcs}{24}{%
  \ifstrequal{#1}{dc_chi_drop}{10}{%
  \ifstrequal{#1}{dc_dipath_pairs}{42}{%
  \ifstrequal{#1}{dc_orbits}{4}{%
  \ifstrequal{#1}{dc_order}{12}{%
  \ifstrequal{#1}{dc_others}{11}{%
  \ifstrequal{#1}{dc_pairs}{66}{%
  \ifstrequal{#1}{four_graphs}{729}{%
  \ifstrequal{#1}{four_order}{4}{%
  \ifstrequal{#1}{group_k_max}{3}{%
  \ifstrequal{#1}{k_max}{8}{%
  \ifstrequal{#1}{lean_claims}{8}{%
  \ifstrequal{#1}{literal_arcs}{196}{%
  \ifstrequal{#1}{literal_k_max}{3}{%
  \ifstrequal{#1}{main_claims}{3}{%
  \ifstrequal{#1}{main_lean}{3}{%
  \ifstrequal{#1}{n_max}{68}{%
  \ifstrequal{#1}{rot12_abs_cliques}{26{,}474}{%
  \ifstrequal{#1}{rot12_dc_count}{12}{%
  \ifstrequal{#1}{rot12_graphs}{59{,}049}{%
  \ifstrequal{#1}{supporting_lemmas_lean}{4}{%
  \ifstrequal{#1}{written_claims}{0}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{all_claims}{eight}{%
  \ifstrequal{#1}{arcs_checked}{two thousand ninety-six}{%
  \ifstrequal{#1}{compared_claims}{four}{%
  \ifstrequal{#1}{dc_adj_pairs}{twenty-four}{%
  \ifstrequal{#1}{dc_arcs}{twenty-four}{%
  \ifstrequal{#1}{dc_chi_drop}{ten}{%
  \ifstrequal{#1}{dc_dipath_pairs}{forty-two}{%
  \ifstrequal{#1}{dc_orbits}{four}{%
  \ifstrequal{#1}{dc_order}{twelve}{%
  \ifstrequal{#1}{dc_others}{eleven}{%
  \ifstrequal{#1}{dc_pairs}{sixty-six}{%
  \ifstrequal{#1}{four_graphs}{seven hundred twenty-nine}{%
  \ifstrequal{#1}{four_order}{four}{%
  \ifstrequal{#1}{group_k_max}{three}{%
  \ifstrequal{#1}{k_max}{eight}{%
  \ifstrequal{#1}{lean_claims}{eight}{%
  \ifstrequal{#1}{literal_arcs}{one hundred ninety-six}{%
  \ifstrequal{#1}{literal_k_max}{three}{%
  \ifstrequal{#1}{main_claims}{three}{%
  \ifstrequal{#1}{main_lean}{three}{%
  \ifstrequal{#1}{n_max}{sixty-eight}{%
  \ifstrequal{#1}{rot12_abs_cliques}{twenty-six thousand four hundred seventy-four}{%
  \ifstrequal{#1}{rot12_dc_count}{twelve}{%
  \ifstrequal{#1}{rot12_graphs}{fifty-nine thousand forty-nine}{%
  \ifstrequal{#1}{supporting_lemmas_lean}{four}{%
  \ifstrequal{#1}{written_claims}{zero}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{dc_witness_rows}{%
$u_0\to u_1$ & $v_1$ & $v_3$ & $\{u_1\}$ & $\{u_0\}$ \\
$u_0\to v_0$ & $v_5$ & $u_5$ & $\{v_0\}$ & $\{u_0\}$ \\
$v_0\to u_3$ & $u_4$ & $v_1$ & $\{u_3\}$ & $\{v_0\}$ \\
$v_1\to v_0$ & $u_3$ & $u_1$ & $\{v_0\}$ & $\{v_1\}$ \\
  }{%
  \ifstrequal{#1}{family_rows}{%
1 & 12 & 2 & 24 & 24 & 42 \\
2 & 20 & 3 & 60 & 60 & 130 \\
3 & 28 & 4 & 112 & 112 & 266 \\
4 & 36 & 5 & 180 & 180 & 450 \\
  }{%
  \textbf{[MISSING TABLE: #1]}}}%
}

\title[Explicit deeply critical oriented cliques of even order]{Explicit Deeply Critical Oriented Cliques of Orders 12 and $8k+4$: Independent Construction and Lean~4 Verification}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 16, 2026}
\subjclass[2020]{05C15, 05C20, 05C25}
\keywords{oriented colouring, oriented chromatic number, deeply critical oriented clique, Cayley digraph, dicyclic group, counterexample, Lean~4}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $3$ of $3$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/arxiv-2103-17140-deeply-critical-oriented-clique}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Duffy, Pavan P D, Sandeep and Sen conjectured that a deeply critical oriented clique of order $n$ exists if and only if $n$ is odd, $n\ge 5$ and $n\ne 7$ (arXiv:2103.17140v1, Conjecture 4). An oriented clique of order $n$ is deeply critical when deleting any arc lowers its oriented chromatic number from $n$ to $n-2$. A disproof of the only-if direction via deeply critical oriented Cayley graphs of a non-abelian group of even order was announced earlier by Primaskun, Duffy and Zhou in a December 2025 AustMS talk abstract (which does not specify the group or orders). Independently, we give an explicit deeply critical oriented clique on 12 vertices and 24 arcs, built from two directed 6-cycles, and prove that for every $k\ge 1$ the Cayley digraph of the dicyclic group of order $8k+4$ with connection set $\{r,\dots,r^k,s\}$ is a deeply critical oriented clique; its $k=1$ member is the graph on 12 vertices. Pure-kernel Lean 4 checks all 8 of 8 tracked results (3 of 3 main results, the $k=1$ identification, and all 4 supporting results, with zero written-only claims). Even orders outside this $8k+4$ family are not covered by our construction. Companion page and archive: \url{https://mathdiscoveries.org/results/arxiv-2103-17140-deeply-critical-oriented-clique}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

An \emph{oriented graph} is a digraph with no loops and no pair of opposite arcs. An \emph{oriented colouring} assigns colours to the vertices so that adjacent vertices get different colours and all arcs between two colour classes point the same way. The least number of colours in an oriented colouring of $G$ is the \emph{oriented chromatic number} $\chio(G)$. An \emph{absolute oriented clique} is an oriented graph $G$ with $\chio(G)=|V(G)|$, so that every oriented colouring uses a distinct colour on each vertex. Deleting one arc can lower $\chio$ by at most two (Lemma~\ref{lem:drop}). Following Borodin, Fon-Der-Flaass, Kostochka, Raspaud and Sopena~\cite{bfkrs2001}, an oriented graph is \emph{deeply critical} if every arc deletion lowers $\chio$ by exactly two. Borodin et al.\ constructed deeply critical oriented cliques of every order $2\cdot 3^m-1$~\cite{bfkrs2001}, all of them odd. Duffy, Pavan P D, Sandeep and Sen~\cite{dpss2023} proved that a deeply critical oriented clique exists for every odd order $n\ge 9$~\cite[Theorem~3]{dpss2023}; together with the directed $5$-cycle at $n=5$, this settles the ``if'' direction of their conjecture. They remarked that there is ``a lack of examples of such oriented graphs of even order, despite intensive computer search'', and they stated the following conjecture~\cite[Conjecture~4]{dpss2023}.

\begin{quote}
\textbf{Conjecture of Duffy, Pavan P D, Sandeep and Sen.} \emph{There exists a deeply critical oriented clique of order $n$, if and only if $n$ is odd, $n\ge 5$, and $n\ne 7$.}
\end{quote}

They also proved that no circulant oriented clique of even order is deeply critical~\cite[Theorem~5]{dpss2023}. An earlier public announcement of a disproof of the ``only if'' direction appeared in a December 2025 AustMS talk abstract by Primaskun, Duffy and Zhou~\cite{primaskun2025}, which announces a family of deeply critical oriented Cayley graphs of a non-abelian group of even order without specifying the group or the orders. Independently, we obtain explicit constructions and complete proofs outside circulant Cayley graphs via Cayley digraphs of the non-abelian dicyclic groups $\Dic_{2k+1}$ of orders $8k+4$ ($k\ge 1$); because the conference abstract~\cite{primaskun2025} does not state the underlying group or orders, we cannot determine from it whether the announced family coincides with or overlaps our dicyclic family. Let $D_{12}$ be the oriented graph with vertices $u_i$ and $v_i$ for $i\in\ZZ_6$ and the $\val{dc_arcs}$ arcs
\begin{align*}
  u_i&\to u_{i+1}, & u_i&\to v_i,\\
  v_i&\to u_{i+3}, & v_{i+1}&\to v_i \qquad(i\in\ZZ_6).
\end{align*}
For $k\ge 1$ let $G_k$ be the Cayley digraph of the dicyclic group $\Dic_{2k+1}$ of order $8k+4$ with connection set $\{r,r^2,\dots,r^k,s\}$ (Definition~\ref{def:gk}).

\begin{highlightbox}
\begin{theorem}[A deeply critical oriented clique of order~$\val{dc_order}$]\label{thm:dc12}
The oriented graph $D_{12}$ is a deeply critical oriented clique of order $\val{dc_order}$.
\end{theorem}

\begin{theorem}[A dicyclic family]\label{thm:family}
For every $k\ge 1$, the Cayley digraph $G_k$ is a deeply critical oriented clique of order $8k+4$.
\end{theorem}

\begin{corollary}[Disproof of the only-if direction]\label{cor:disproof}
The ``only if'' direction of Conjecture~4 of~\cite{dpss2023} is false: not every even order $n\ge 2$ forbids deeply critical oriented cliques.
\end{corollary}
\end{highlightbox}

Theorem~\ref{thm:dc12} alone refutes the conjecture, and its proof in Section~\ref{sec:dc12} uses only $D_{12}$. Theorem~\ref{thm:family} is proved separately in Section~\ref{sec:family}, and Proposition~\ref{prop:dc12-g1} identifies $D_{12}$ with $G_1$. So deeply critical oriented cliques exist at every order $n\equiv 4\pmod 8$ with $n\ge \val{dc_order}$.

\begin{remark}[What is not proved]\label{rem:scope}
A separate Lean sanity check (\lean{Sanity.lean}) rules out order~$2$, and an exhaustive check of all \val{four_graphs} oriented graphs on \val{four_order} labelled vertices (\texttt{compute.py}, Section~\ref{sec:computation}) finds no deeply critical oriented clique of order~\val{four_order}. Our construction covers even orders $8k+4\ge \val{dc_order}$, and even orders $n\ge 6$ with $n\not\equiv 4\pmod 8$ lie outside our construction and formalization. Our results refute the ``only if'' direction of Conjecture~4; the ``if'' direction is already established by~\cite[Theorem~3]{dpss2023} for all odd $n\ge 9$ and by the directed $5$-cycle for $n=5$. All \val{lean_claims} of \val{all_claims} tracked results in the paper (Theorems~\ref{thm:dc12} and~\ref{thm:family}, Corollaries~\ref{cor:disproof} and~\ref{cor:drop-abs}, Proposition~\ref{prop:dc12-g1}, and Lemmas~\ref{lem:drop}, \ref{lem:clique} and~\ref{lem:witness}) are proved in pure-kernel Lean~4, with the \val{compared_claims} abstract results compared via \texttt{Challenge.lean} and \texttt{comparator.json}.
\end{remark}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.84\textwidth]{figures/discovery_architecture.png}
  \caption{Discovery and proof architecture. Column (i) lists the results, column (ii) how they were found and proved, and column (iii) the proof tier of each result. The tiers and counts are those of the claim ledger of Section~\ref{sec:trust-boundary}, and the declaration count is read from the axiom receipt of the Lean library.}
  \label{fig:architecture}
\end{figure}

The proofs have two ingredients. First, every two vertices of $D_{12}$, and of each $G_k$, are adjacent or joined by a directed path of length two, making the graph an absolute oriented clique (Lemma~\ref{lem:clique}). Second, for each arc $ab$ we name vertices $x$ and $y$ such that, after deleting $ab$, the classes $\{a,x\}$, $\{b,y\}$ and singletons form an oriented $(n-2)$-colouring (Lemma~\ref{lem:witness}); vertex transitivity reduces this to one witness pair per arc orbit. In Lean~4, \val{main_lean} of \val{main_claims} main results and \val{lean_claims} of \val{all_claims} tracked results are checked from the standard axioms, with no \lean{sorry} and no \lean{native_decide}.

\paragraph{Earlier work.}
Borodin et al.~\cite{bfkrs2001} introduced deeply critical oriented graphs and gave the odd-order examples above (recalled in Sopena's survey~\cite{sopena2013}). Duffy, Pavan P D, Sandeep and Sen~\cite{dpss2023} settled odd orders $n\ge 9$~\cite[Theorem~3]{dpss2023}, posed Conjecture~4, proved that no even-order circulant oriented clique is deeply critical~\cite[Theorem~5]{dpss2023}, and reported computer searches. Moving beyond circulants, Primaskun, Duffy and Zhou~\cite{primaskun2025} announced a disproof of Conjecture~4 in a December 2025 AustMS talk abstract via deeply critical oriented Cayley graphs of a non-abelian group of even order (without naming the group or orders). Independently, we construct explicit Cayley digraphs $G_k$ of the non-abelian dicyclic group $\Dic_{2k+1}$ of every order $8k+4$ ($k\ge 1$), with $D_{12}=G_1$ at order $12$; by~\cite[Theorem~5]{dpss2023} and Theorem~\ref{thm:family}, no $G_k$ is circulant. We found no published even-order example in the passages inspected in~\cite{bst2024,ddps2024,nst2024} citing~\cite{bfkrs2001} or~\cite{dpss2023}.

\paragraph{An illustration.}
In the accompanying box, \texttt{dc12()} lists the arcs of $D_{12}$ ($u_i=i$, $v_i=6+i$), \texttt{reach} tests for an arc or $2$-dipath, and \texttt{witness\_\allowbreak{}box()} verifies the hypothesis of Lemma~\ref{lem:clique} on all pairs.

\begin{paperbox}[H]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: $D_{12}$ is an absolute oriented clique\ }},
  labelposition=topline
]
def dc12():  # u_i = i, v_i = 6 + i (i in Z_6)
    A = set()
    for i in range(6):
        A |= {(i, (i + 1) % 6), (i, 6 + i),
              (6 + i, (i + 3) % 6),
              (6 + (i + 1) % 6, 6 + i)}
    return A
def reach(A, x, y):  # x->y or 2-path x->z->y
    return (x, y) in A or any(
        (x, z) in A and (z, y) in A
        for z in range(12))
def witness_box():
    A = dc12()
    ok = all(reach(A, x, y) or reach(A, y, x)
             for x in range(12)
             for y in range(x + 1, 12))
    print(len(A), ok)
witness_box()
\end{Verbatim}
\end{paperbox}

\noindent Output: \texttt{\val{dc_arcs} True} (checked by \texttt{compute.py}). Section~\ref{sec:setup} gives definitions and four supporting results, Section~\ref{sec:dc12} proves Theorem~\ref{thm:dc12} and Corollary~\ref{cor:disproof}, Section~\ref{sec:family} proves Theorem~\ref{thm:family}, Sections~\ref{sec:computation}--\ref{sec:trust-boundary} report computations and the trust boundary, and Section~\ref{sec:prior} covers prior work and open questions.

\section{Definitions, Notation, and Setup}\label{sec:setup}

We follow~\cite{dpss2023}. For a digraph $G$ we write $x\to y$ when $xy$ is an arc, $N^+(x)$ and $N^-(x)$ for the out- and in-neighbourhoods, and we call $x$ and $y$ \emph{adjacent} if $x\to y$ or $y\to x$.

\begin{definition}[Oriented graphs and colourings~\cite{dpss2023}]\label{def:basic}
An \emph{oriented graph} is a digraph $G$ with no loop $x\to x$ and no pair of arcs $x\to y$, $y\to x$. An \emph{oriented $k$-colouring} of $G$ is a map $\varphi\colon V(G)\to\{1,\dots,k\}$ such that
(i) $\varphi(x)\ne\varphi(y)$ for every arc $xy$, and
(ii) for all arcs $xy$ and $uv$, if $\varphi(x)=\varphi(v)$ then $\varphi(y)\ne\varphi(u)$.
The \emph{oriented chromatic number} $\chio(G)$ is the least $k$ such that $G$ has an oriented $k$-colouring. $G$ is an \emph{absolute oriented clique} if $\chio(G)=|V(G)|$. For an arc $ab$, $G-ab$ is $G$ with this arc deleted.
\end{definition}

\begin{definition}[Deeply critical oriented cliques~\cite{bfkrs2001,dpss2023}]\label{def:deep}
An oriented graph $G$ is \emph{deeply critical} if $\chio(G-ab)=\chio(G)-2$ for every arc $ab$. A \emph{deeply critical oriented clique} is a deeply critical oriented graph that is an absolute oriented clique.
\end{definition}

Clause~(ii) says that no two colour classes $P$ and $Q$ have an arc from $P$ to $Q$ and an arc from $Q$ to $P$; with $P=Q$ it also forbids arcs inside a class. So a partition of $V(G)$ into classes is an oriented colouring exactly when no class contains an arc and, for every two classes, all arcs between them point the same way.

\begin{lemma}[Deleting an arc]\label{lem:drop}
For every arc $ab$ of an oriented graph $G$ and every $k\ge 0$, if $G-ab$ admits an oriented $k$-colouring then $G$ admits an oriented $(k+2)$-colouring.
\end{lemma}

\begin{proof}
Let $\psi$ be an oriented $k$-colouring of $G-ab$, and let $\varphi$ agree with $\psi$ except that $a$ and $b$ get two new colours $k+1$ and $k+2$. Each new colour is used once, so $\varphi(p)=\varphi(q)$ implies $\psi(p)=\psi(q)$. Hence a violation of clause~(i) or~(ii) for $\varphi$ that uses only arcs of $G-ab$ is also a violation for $\psi$. Clause~(i) holds for the arc $ab$, since $\varphi(a)\ne\varphi(b)$. If clause~(ii) fails for arcs $xy=ab$ and $uv$, then $\varphi(v)=\varphi(a)$ and $\varphi(u)=\varphi(b)$ force $v=a$ and $u=b$, so $b\to a$, which is impossible in an oriented graph. The case $uv=ab$ is symmetric. So $\varphi$ is an oriented $(k+2)$-colouring of $G$.
\end{proof}

In particular, $\chio(G)\le\chio(G-ab)+2$ for every arc $ab$ of an oriented graph $G$.

\begin{corollary}[Arc-deletion lower bound]\label{cor:drop-abs}
If $G$ is an absolute oriented clique of order $n$ and $ab$ is an arc of $G$, then $G-ab$ admits no oriented $k$-colouring for any $k<n-2$.
\end{corollary}

\begin{proof}
If $G-ab$ had an oriented $k$-colouring with $k<n-2$, then Lemma~\ref{lem:drop} would give an oriented $(k+2)$-colouring of $G$ with $k+2<n$, contradicting $\chio(G)=n$.
\end{proof}

Hence, for an absolute oriented clique $G$ of order $n$, the equality $\chio(G-ab)=n-2$ holds if and only if $G-ab$ admits an oriented $(n-2)$-colouring.

\begin{lemma}[Absolute cliques from directed paths]\label{lem:clique}
Let $G$ be a digraph on $n$ vertices in which every two distinct vertices are adjacent or are the ends of a directed path of length two. Then $G$ admits no oriented $k$-colouring for any $k<n$.
\end{lemma}

\begin{proof}
Let $\varphi$ be an oriented $k$-colouring of $G$ with $k<n$. By the pigeonhole principle, there are distinct vertices $x\ne y$ with $\varphi(x)=\varphi(y)$. If $x$ and $y$ are adjacent, clause~(i) gives $\varphi(x)\ne\varphi(y)$. If $x\to z\to y$ (or $y\to z\to x$), then clause~(ii) for the arcs $xz$ and $zy$ (or $yz$ and $zx$) gives $\varphi(z)\ne\varphi(z)$, which is absurd. Hence no oriented $k$-colouring exists for $k<n$.
\end{proof}

Under the same pairwise hypothesis, every oriented colouring of $G$ is injective; if $G$ is an oriented graph, assigning distinct colours to all $n$ vertices gives an oriented $n$-colouring (clause~(i) holds because there are no loops, and clause~(ii) holds because there are no opposite arcs), so $\chio(G)=n$ and $G$ is an absolute oriented clique.

\ifdefined\hcsMarkTBLoaded\else\ifdefined\needspace\needspace{15\baselineskip}\fi\fi
\begin{lemma}[Deletion witnesses]\label{lem:witness}
Let $G$ be an oriented graph of order $n$ with an arc $ab$, and let $x,y$ be vertices such that
\begin{enumerate}
\item[(1)] $b\to x$;
\item[(2)] $a$ and $x$ are not adjacent;
\item[(3)] $N^+(a)\cap N^-(x)=\{b\}$;
\item[(4)] $N^+(x)\cap N^-(a)=\emptyset$;
\item[(5)] $y\to a$;
\item[(6)] $y$ and $b$ are not adjacent;
\item[(7)] $N^+(y)\cap N^-(b)=\{a\}$;
\item[(8)] $N^+(b)\cap N^-(y)=\emptyset$;
\item[(9)] $x\not\to y$.
\end{enumerate}
Then $G-ab$ admits an oriented $(n-2)$-colouring.
\end{lemma}

\begin{proof}
There are no loops, so $a\ne b$ and $x\ne b$ by~(1) and $y\ne a$ by~(5). If $x=a$, then~(1) gives $b\to a$ against $a\to b$; if $y=b$, then~(5) gives $b\to a$ again. Finally $x\ne y$, since $y$ is adjacent to $a$ by~(5) and $x$ is not by~(2), so $a,b,x,y$ are distinct. We check the criterion above in $H=G-ab$ for the partition into $\{a,x\}$, $\{b,y\}$ and the singletons $\{c\}$ for the other $n-4$ vertices. No class contains an arc, by~(2) and~(6). Two singletons are joined by at most one arc because $G$ is oriented. Let $c\notin\{a,b,x,y\}$. Opposite arcs between $\{a,x\}$ and $\{c\}$ would be $a\to c\to x$ or $x\to c\to a$. The first puts $c$ in $N^+(a)\cap N^-(x)=\{b\}$ by~(3), and the second is excluded by~(4). In the same way, (7) and~(8) exclude $y\to c\to b$ and $b\to c\to y$. It remains to compare $\{a,x\}$ with $\{b,y\}$. In $G$ we have $a\to b$, which is deleted in $H$, and $b\to x$, $y\to a$, $x\not\to y$ by~(1), (5) and~(9). As $G$ is oriented, $b\not\to a$, $x\not\to b$ and $a\not\to y$. So every arc of $H$ between the two classes goes from $\{b,y\}$ to $\{a,x\}$. The colouring has $2+(n-4)=n-2$ classes.
\end{proof}

An \emph{automorphism} of $G$ is a permutation $\sigma$ of $V(G)$ with $\sigma(x)\to\sigma(y)$ exactly when $x\to y$. Conditions (1)--(9) are stated in terms of arcs only, so an automorphism carries a witness pair $(x,y)$ for $ab$ to the witness pair $(\sigma x,\sigma y)$ for $\sigma(a)\sigma(b)$.

\section{Proof of Theorem~\ref{thm:dc12}}\label{sec:dc12}

\begin{definition}[The oriented graph $D_{12}$]\label{def:dc12}
$D_{12}$ has vertices $u_i,v_i$ for $i\in\ZZ_6$ and arcs $u_i\to u_{i+1}$, $u_i\to v_i$, $v_i\to u_{i+3}$ and $v_{i+1}\to v_i$. The Lean library numbers $u_i$ as $i$ and $v_i$ as $6+i$.
\end{definition}

Reading off the arcs gives the neighbourhoods
\begin{align*}
  N^+(u_i)&=\{u_{i+1},v_i\}, & N^-(u_i)&=\{u_{i-1},v_{i-3}\},\\
  N^+(v_i)&=\{u_{i+3},v_{i-1}\}, & N^-(v_i)&=\{u_i,v_{i+1}\}.
\end{align*}
The rotation $\rho$ with $\rho(u_i)=u_{i+1}$ and $\rho(v_i)=v_{i+1}$ is an automorphism. Its powers carry $u_0$ to every $u_i$ and $v_0$ to every $v_i$.

\begin{proof}[Proof of Theorem~\ref{thm:dc12}]
\emph{Orientation.} There are no loops. The arcs among the $u_i$ form the directed cycle $u_0\to u_1\to\dots\to u_5\to u_0$, and those among the $v_i$ form the reverse cycle $v_5\to v_4\to\dots\to v_0\to v_5$; neither contains a pair of opposite arcs. An arc from $v_i$ to some $u_j$ has $j=i+3$, and an arc from $u_j$ to some $v_i$ has $i=j$. These never both hold, because $3\ne 0$ in $\ZZ_6$.

\emph{Absolute clique.} By the rotation it suffices to check the pairs containing $u_0$ or $v_0$. From the table, $N^+(u_0)\cup N^-(u_0)=\{u_1,v_0,u_5,v_3\}$, the out-neighbours of $u_1$ and $v_0$ are $u_2,v_1,u_3,v_5$, and the in-neighbours of $u_5$ and $v_3$ are $u_4,v_2,u_3,v_4$. These sets cover the other $\val{dc_others}$ vertices. Likewise $N^+(v_0)\cup N^-(v_0)=\{u_3,v_5,u_0,v_1\}$, the out-neighbours of $u_3$ and $v_5$ are $u_4,v_3,u_2,v_4$, and the in-neighbours of $u_0$ and $v_1$ are $u_5,v_3,u_1,v_2$. Again the other $\val{dc_others}$ vertices are covered. By Lemma~\ref{lem:clique}, $D_{12}$ is an absolute oriented clique, so $\chio(D_{12})=\val{dc_order}$.

\emph{Deletions.} The rotation splits the $\val{dc_arcs}$ arcs into $\val{dc_orbits}$ orbits of $6$ arcs, represented by $u_0\to u_1$, $u_0\to v_0$, $v_0\to u_3$ and $v_1\to v_0$. Table~\ref{tab:witness} gives a witness pair for each representative, together with the sets in conditions~(3) and~(7). Each condition of Lemma~\ref{lem:witness} can be read off the neighbourhood table. For example, for $u_0\to u_1$ with $(x,y)=(v_1,v_3)$: $u_1\to v_1$; $v_1\notin\{u_1,v_0,u_5,v_3\}$; $N^+(u_0)\cap N^-(v_1)=\{u_1,v_0\}\cap\{u_1,v_2\}=\{u_1\}$; $N^+(v_1)\cap N^-(u_0)=\{u_4,v_0\}\cap\{u_5,v_3\}=\emptyset$; $v_3\to u_0$; $v_3\notin\{u_2,v_1,u_0,v_4\}$; $N^+(v_3)\cap N^-(u_1)=\{u_0,v_2\}\cap\{u_0,v_4\}=\{u_0\}$; $N^+(u_1)\cap N^-(v_3)=\{u_2,v_1\}\cap\{u_3,v_4\}=\emptyset$; and $v_1\not\to v_3$. By the remark after Lemma~\ref{lem:witness}, the rotation supplies witness pairs for all $\val{dc_arcs}$ arcs. Lemmas~\ref{lem:witness} and~\ref{lem:drop} then give $\chio(D_{12}-ab)=\val{dc_chi_drop}=\chio(D_{12})-2$ for every arc $ab$.
\end{proof}

\begin{table}[!htbp]\papertablefit{1}
\centering
\caption{Witness pairs $(x,y)$ of Lemma~\ref{lem:witness} for one arc $ab$ in each rotation orbit of $D_{12}$, with the sets of conditions~(3) and~(7). The sets of conditions~(4) and~(8) are empty. Python computation.}
\label{tab:witness}
\small
\begin{tabular}{@{}lllll@{}}
\toprule
arc $ab$ & $x$ & $y$ & $N^+(a)\cap N^-(x)$ & $N^+(y)\cap N^-(b)$ \\
\midrule
\valtable{dc_witness_rows}
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Corollary~\ref{cor:disproof}]
By Theorem~\ref{thm:dc12}, $D_{12}$ is a deeply critical oriented clique of even order $\val{dc_order}\ge 2$. The ``only if'' direction of the conjecture asserts that every even order $n\ge 2$ forbids deeply critical oriented cliques.
\end{proof}

\section{The Dicyclic Family}\label{sec:family}

This section proves Theorem~\ref{thm:family} independently of Section~\ref{sec:dc12}, recovering it at $k=1$.

\begin{definition}[The digraphs $G_k$]\label{def:gk}
Fix $k\ge 1$ and put $M=4k+2$ and $m=2k+1$, so that $M=2m$. The dicyclic group $\Dic_{2k+1}=\langle r,s\mid r^M=1,\ s^2=r^m,\ srs^{-1}=r^{-1}\rangle$ has the $8k+4$ elements $R_i=r^i$ and $F_i=r^is$ for $i\in\ZZ_M$. Let $S=\{r,r^2,\dots,r^k,s\}$. The Cayley digraph $G_k$ has vertex set $\Dic_{2k+1}$ and an arc $u\to uh$ for every $u$ and every $h\in S$. The Lean definition \lean{dicClique}\,$k$ numbers $R_i$ as $i$ and $F_i$ as $M+i$.
\end{definition}

The relations $sr=r^{-1}s$, $s^2=r^m$ and $r^M=1$ reduce every word in $r,s$ to $r^is^e$ ($i\in\ZZ_M$, $e\in\{0,1\}$). Conversely, setting $\zeta=e^{2\pi\mathrm{i}/M}$ (order $M$, $\zeta^m=-1$), the matrices
\[
  \Phi(r)=\begin{pmatrix}\zeta & 0\\ 0 & \zeta^{-1}\end{pmatrix},
  \qquad
  \Phi(s)=\begin{pmatrix}0 & 1\\ -1 & 0\end{pmatrix}
\]
satisfy $\Phi(r)^M=I$, $\Phi(s)^2=-I=\Phi(r)^m$ and $\Phi(s)\Phi(r)\Phi(s)^{-1}=\Phi(r)^{-1}$, defining a homomorphism $\Phi\colon\Dic_{2k+1}\to\mathrm{SU}(2)$. Under $\Phi$, $R_i\mapsto\operatorname{diag}(\zeta^i,\zeta^{-i})$ and $F_i\mapsto\left(\begin{smallmatrix}0 & \zeta^i\\ -\zeta^{-i} & 0\end{smallmatrix}\right)$ yield $2M=8k+4$ distinct matrices, so the normal form $r^is^e$ is unique and $|\Dic_{2k+1}|=8k+4$.

The relations give $r^i\cdot r^js^e=r^{i+j}s^e$, $r^is\cdot r^j=r^{i-j}s$ and $r^is\cdot r^js=r^{i-j+m}$. Write $T=\{1,\dots,k\}$. Then
\begin{align*}
  N^+(R_i)&=\{R_{i+t}:t\in T\}\cup\{F_i\},\\
  N^-(R_i)&=\{R_{i-t}:t\in T\}\cup\{F_{i+m}\},\\
  N^+(F_i)&=\{F_{i-t}:t\in T\}\cup\{R_{i+m}\},\\
  N^-(F_i)&=\{F_{i+t}:t\in T\}\cup\{R_i\}.
\end{align*}
For every $g$, left multiplication $u\mapsto gu$ is an automorphism of $G_k$, because $(gu)^{-1}(gv)=u^{-1}v$. It carries the identity $1=R_0$ to $g$ and the arc $1\to h$ to the arc $g\to gh$.

\begin{proposition}[$D_{12}$ is $G_1$]\label{prop:dc12-g1}
The map $u_i\mapsto R_i$, $v_i\mapsto F_i$ is an isomorphism from $D_{12}$ to $G_1$, and it is the identity on the Lean vertex numbering.
\end{proposition}

\begin{proof}
For $k=1$ we have $M=6$, $m=3$ and $T=\{1\}$. The out-neighbourhoods above become $N^+(R_i)=\{R_{i+1},F_i\}$ and $N^+(F_i)=\{F_{i-1},R_{i+3}\}$, which match $N^+(u_i)$ and $N^+(v_i)$ in Section~\ref{sec:dc12}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family}]
\emph{Orientation.} A Cayley digraph has a loop exactly when $1\in S$, and opposite arcs exactly when $S\cap S^{-1}\ne\emptyset$. Here $1\notin S$. Since $s^4=1$, we have $s^{-1}=s^3=r^ms$, so $S^{-1}=\{r^{M-t}:t\in T\}\cup\{r^ms\}$. The exponents $M-t$ lie in $[3k+2,4k+1]$, which is disjoint from $[1,k]$, and $r^ms\ne s$. So $G_k$ is oriented.

\emph{Absolute clique.} By the automorphisms it suffices to show that each $w\ne 1$ is adjacent to $1$ or joined to it by a directed path of length two. Such $w$ form the set $S\cup S^{-1}\cup S^2\cup(S^2)^{-1}$, where $S^2=\{hh':h,h'\in S\}$. Among the rotations this set contains $r^j$ for $j$ in $[1,k]$ and $[3k+2,4k+1]$ (from $S\cup S^{-1}$), in $[2,2k]$ and $\{2k+1\}$ (from $r^tr^{t'}$ and $s^2=r^m$), and in $[2k+2,4k]$ (their inverses). These cover $[1,4k+1]$. Among the coset elements $r^js$, it contains $j=0$ and $j=2k+1$ (from $s$ and $s^{-1}$), $j\in[1,k]$ (from $r^ts$), and $j\in[3k+2,4k+1]$ (from $sr^t=r^{-t}s$). Since $(r^js)^{-1}=r^{j+m}s$, the inverses of the last two groups give $j\in[2k+2,3k+1]$ and $j\in[k+1,2k]$. These cover $\ZZ_M$. By Lemma~\ref{lem:clique}, $G_k$ is an absolute oriented clique, so $\chio(G_k)=8k+4$.

\emph{Deletions.} By the automorphisms it suffices to give a witness pair for each arc $1\to h$ with $h\in S$; the translate $(gx,gy)$ is then a witness pair for $g\to gh$. Every condition of Lemma~\ref{lem:witness} reduces to an index comparison in $\ZZ_M$ using $1\le t,t'\le k$, $m=2k+1$ and $M=4k+2$.

\ifdefined\needspace\needspace{4\baselineskip}\fi
\noindent\emph{Case 1: $h=r^t$ ($1\le t\le k$), with $(x,y)=(F_t,F_m)$.}\nopagebreak
\begin{enumerate}[itemsep=0pt, topsep=2pt, parsep=0pt]
\item[(1)] $R_t\to F_t$.
\item[(2)] The neighbours of $R_0$ are $R_{\pm t'}$, $F_0$ and $F_m$, and $t\notin\{0,m\}$.
\item[(3)] $N^+(R_0)\cap N^-(F_t)=\{R_t\}$, since $F_0=F_{t+t'}$ would need $t+t'\equiv 0\pmod M$, whereas $2\le t+t'\le 2k$.
\item[(4)] $N^+(F_t)\cap N^-(R_0)=\emptyset$: $F_{t-t'}=F_m$ needs $t-t'\equiv m\pmod M$ ($|t-t'|<k$), and $R_{t+m}=R_{-t'}$ needs $t+t'+m\equiv 0\pmod M$ ($2k+3\le t+t'+m\le 4k+1$).
\item[(5)] $F_m\to R_{2m}=R_0$.
\item[(6)] The neighbours of $R_t$ among the $F_j$ are $F_t$ and $F_{t+m}$, and $m\notin\{t,t+m\}$.
\item[(7)] $N^+(F_m)\cap N^-(R_t)=\{R_0\}$, since $R_0\to R_t$ and $F_{m-t'}=F_{t+m}$ would need $t+t'\equiv 0\pmod M$.
\item[(8)] $N^+(R_t)\cap N^-(F_m)=\emptyset$, since $R_{t+t'}=R_m$ would need $t+t'=2k+1$ while $t+t'\le 2k$, and $F_t=F_{m+t'}$ would need $t-t'\equiv m\pmod M$.
\item[(9)] The out-neighbours of $F_t$ among the $F_j$ are $F_{t-t'}$, and $t-t'\not\equiv m\pmod M$.
\end{enumerate}

\ifdefined\needspace\needspace{4\baselineskip}\fi
\noindent\emph{Case 2: $h=s$, with $(x,y)=(F_{-1},R_{-1})$.}\nopagebreak
\begin{enumerate}[itemsep=0pt, topsep=2pt, parsep=0pt]
\item[(1)] $F_0\to F_{-1}$.
\item[(2)] The neighbours of $R_0$ among the $F_j$ are $F_0$ and $F_m$, and $-1\notin\{0,m\}$.
\item[(3)] $N^+(R_0)\cap N^-(F_{-1})=\{F_0\}$, since $R_t=R_{-1}$ would need $t\equiv -1\pmod M$.
\item[(4)] $N^+(F_{-1})\cap N^-(R_0)=\emptyset$: $R_{m-1}=R_{-t}$ needs $2k+t\equiv 0\pmod M$ ($2k+1\le 2k+t\le 3k$), and $F_{-1-t}=F_m$ needs $t\equiv 2k\pmod M$ ($t\le k$).
\item[(5)] $R_{-1}\to R_0$.
\item[(6)] The neighbours of $F_0$ among the $R_j$ are $R_0$ and $R_m$, and $-1\notin\{0,m\}$.
\item[(7)] $N^+(R_{-1})\cap N^-(F_0)=\{R_0\}$, since $F_{-1}=F_t$ would need $t\equiv -1\pmod M$.
\item[(8)] $N^+(F_0)\cap N^-(R_{-1})=\emptyset$, since $R_m=R_{-1-t}$ would need $2k+2+t\equiv 0\pmod M$ with $2k+3\le 2k+2+t\le 3k+2<M$, and $F_{-t}=F_{m-1}$ would need $t\equiv -2k\pmod M$, that is $t=2k+2>k$.
\item[(9)] $F_{-1}$ has sole $R$-out-neighbour $R_{m-1}\ne R_{-1}$.
\end{enumerate}
In both cases Lemmas~\ref{lem:witness} and~\ref{lem:drop} and Corollary~\ref{cor:drop-abs} give $\chio(G_k-ab)=8k+2=\chio(G_k)-2$ for every arc $ab$.
\end{proof}

By Theorem~\ref{thm:family} and~\cite[Theorem~5]{dpss2023}, no $G_k$ is isomorphic to a circulant digraph; at $k=1$, translating the witnesses above recovers Table~\ref{tab:witness} (checked in \texttt{compute.py}).

\section{Computational Verification}\label{sec:computation}

The Lean~4 library \texttt{Deeply\penalty5000{}Critical\penalty5000{}Oriented\penalty5000{}Clique} proves all \val{lean_claims} of \val{all_claims} tracked results (root module \texttt{Deeply\allowbreak{}Critical\allowbreak{}Oriented\allowbreak{}Clique.\allowbreak{}Verify} auditing all \val{lean_claims} declarations; \texttt{Challenge.lean}/\allowbreak{}\texttt{comparator.json} comparing the \val{compared_claims} abstract results). Its deep-criticality definition asks for an oriented $(n-2)$-colouring of $G-ab$ for every arc, and kernel-checked Corollary~\ref{cor:drop-abs} supplies the matching lower bound $\chio(G-ab)\ge n-2$. Colours are $0,\dots,k-1$, and $n-2$ does not truncate because an arc forces $n\ge 2$. Every audited declaration uses at most \texttt{propext}, \texttt{Classical.\allowbreak{}choice} and \texttt{Quot.sound} (Proposition~\ref{prop:dc12-g1} and Lemmas~\ref{lem:clique} and~\ref{lem:witness} omit \texttt{Classical.\allowbreak{}choice}), with no \lean{sorry} and no \lean{native_decide}. \lean{Sanity.lean} checks $C_5$, $C_3$, order~$2$, $G_2$, and six hypothesis-satisfiability witnesses.

The hermetic exact-integer script \texttt{compute.py} reads no manuscript file. First, it builds $\Dic_{2k+1}$, checks the group axioms ($k\le\val{group_k_max}$) and faithful $2\times 2$ representation over $\ZZ[x]/(x^m+1)$ ($k\le\val{k_max}$), builds $G_k$ through order $\val{n_max}$ (the first four shown in Table~\ref{tab:family}), and confirms \lean{dicClique}~$k$ matches $G_k$ with $D_{12}=G_1$. Second, for $k\le\val{k_max}$ it checks orientation, out-degree $k+1$ and Lemma~\ref{lem:clique}. Third, across all $\val{arcs_checked}$ arcs it checks the nine witness conditions and $(n-2)$-colouring of $G_k-ab$, testing clause~(ii) on every arc pair for $k\le\val{literal_k_max}$ ($\val{literal_arcs}$ deletions). Fourth, for $D_{12}$ it checks rotation, coverage, Table~\ref{tab:witness}, and exhaustively $\chio(D_{12})=\val{dc_order}$ and $\chio(D_{12}-ab)=\val{dc_chi_drop}$ on all $\val{dc_arcs}$ arcs. Fifth, none of the $\val{four_graphs}$ labelled oriented graphs of order $\val{four_order}$ is a deeply critical oriented clique.

\begin{table}[!htbp]\papertablefit{2}
\centering
\caption{Small members $G_k$: order, out-degree, arcs, and pairs joined by an arc or a two-dipath only. Python computation.}
\label{tab:family}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$k$ & $n$ & out-degree & arcs & adjacent & by a path \\
\midrule
\valtable{family_rows}
\bottomrule
\end{tabular}
\end{table}

At order $\val{dc_order}$, \texttt{compute.py} classifies all oriented graphs on $\{u_i,v_i:i\in\ZZ_6\}$ invariant under $\rho(u_i)=u_{i+1}$, $\rho(v_i)=v_{i+1}$: since $\rho^3$ reverses antipodal intralayer arcs, two intralayer steps per layer and six cross-layer offsets give $3^{10}=\val{rot12_graphs}$ graphs. Two exact observations make the sweep exhaustive. For any oriented graph, if distinct $u,v$ are non-adjacent with no joining $2$-dipath, then merging $\{u,v\}$ with the remaining $n-2$ singletons creates no internal arc and no opposite arcs with any singleton $w$ (as $u\to w\to v$ and $v\to w\to u$ are absent), yielding an oriented $(n-1)$-colouring (converse of Lemma~\ref{lem:clique}). Moreover, in an absolute clique of order $n$, deleting $ab$ breaks incompatibility only for pairs meeting $\{a,b\}$, so by refinement $\chio(G-ab)=n-2$ if and only if merging two disjoint pairs $\{a,x\}$, $\{b,y\}$ or one triple $\{a,b,w\}$ yields an oriented $(n-2)$-colouring. Of the $\val{rot12_graphs}$ graphs, $\val{rot12_abs_cliques}$ are absolute oriented cliques; exactly $\val{rot12_dc_count}$ of those cliques are deeply critical, and all $\val{rot12_dc_count}$ are isomorphic to $D_{12}$ (two opposite layer orientations times six cross-layer shifts), each confirmed exhaustively ($\chio(G)=\val{dc_order}$, $\chio(G-ab)=\val{dc_chi_drop}$ on every arc orbit).

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Deeply\penalty5000{}Critical\penalty5000{}Oriented\penalty5000{}Clique} ($8$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $3$ of $3$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 8/8 exact (automated check only). Witness module (Sanity.lean via DeeplyCriticalOrientedClique/receipt.json): 4 non-vacuity witnesses, 2 hypothesis-satisfiability checks, and 4 standalone sanity checks checked by the kernel build.
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($8$ definitions, $8$ theorem signatures), $4$ non-vacuity witnesses, $2$ hypothesis-satisfiability checks, and $4$ standalone sanity checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/arxiv-2103-17140-deeply-critical-oriented-clique}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{3}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:dc12}: A deeply critical oriented clique of order~$\val{dc_order}$ & Lean Kernel & \texttt{Deeply\allowbreak{}Critical\allowbreak{}Oriented\allowbreak{}Clique.\allowbreak{}dc12\_\allowbreak{}deeply\_\allowbreak{}critical} \\
Theorem~\ref{thm:family}: A dicyclic family & Lean Kernel & \texttt{Deeply\allowbreak{}Critical\allowbreak{}Oriented\allowbreak{}Clique.\allowbreak{}dic\allowbreak{}Clique\_\allowbreak{}deeply\_\allowbreak{}critical} \\
Corollary~\ref{cor:disproof}: Disproof of the only-if direction & Lean Kernel & \texttt{Deeply\allowbreak{}Critical\allowbreak{}Oriented\allowbreak{}Clique.\allowbreak{}not\_\allowbreak{}no\_\allowbreak{}even\_\allowbreak{}deeply\_\allowbreak{}critical\_\allowbreak{}oriented\_\allowbreak{}clique} \\
Lemma~\ref{lem:drop}: Deleting an arc & Lean Kernel & \texttt{Deeply\allowbreak{}Critical\allowbreak{}Oriented\allowbreak{}Clique.\allowbreak{}oriented\allowbreak{}Coloring\_\allowbreak{}lift\_\allowbreak{}delete\allowbreak{}Arc} \\
Corollary~\ref{cor:drop-abs}: Arc-deletion lower bound & Lean Kernel & \texttt{Deeply\allowbreak{}Critical\allowbreak{}Oriented\allowbreak{}Clique.\allowbreak{}delete\allowbreak{}Arc\_\allowbreak{}not\_\allowbreak{}colorable\_\allowbreak{}below} \\
Lemma~\ref{lem:clique}: Absolute cliques from directed paths & Lean Kernel & \texttt{Deeply\allowbreak{}Critical\allowbreak{}Oriented\allowbreak{}Clique.\allowbreak{}absolute\_\allowbreak{}of\_\allowbreak{}two\allowbreak{}Dipath} \\
Lemma~\ref{lem:witness}: Deletion witnesses & Lean Kernel & \texttt{Deeply\allowbreak{}Critical\allowbreak{}Oriented\allowbreak{}Clique.\allowbreak{}coloring\_\allowbreak{}of\_\allowbreak{}witness} \\
Proposition~\ref{prop:dc12-g1}: $D_{12}$ is $G_1$ & Lean Kernel & \texttt{Deeply\allowbreak{}Critical\allowbreak{}Oriented\allowbreak{}Clique.\allowbreak{}dc12\_\allowbreak{}iff\_\allowbreak{}dic\allowbreak{}Clique\_\allowbreak{}one} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Prior Work and Open Questions}\label{sec:prior}

Deeply critical oriented graphs were introduced by Borodin, Fon-Der-Flaass, Kostochka, Raspaud and Sopena~\cite{bfkrs2001}, whose odd-order cliques of orders $2\cdot 3^m-1$ are recalled in~\cite{dpss2023} and Sopena's survey~\cite{sopena2013}. Duffy, Pavan P D, Sandeep and Sen~\cite{dpss2023} settled all odd $n\ge 9$~\cite[Theorem~3]{dpss2023} (with $C_5$ at $n=5$), posed Conjecture~4, and proved that no even-order circulant oriented clique is deeply critical~\cite[Theorem~5]{dpss2023}. We read the arXiv source of~\cite{dpss2023} (not the paywalled journal version or full text of~\cite{bfkrs2001}); in the passages inspected in~\cite{bst2024,nst2024} and in~\cite{ddps2024}, deeply critical oriented graphs appear only as background. Our initial literature logs (\texttt{evidence/\allowbreak{}litsearch.md} and \texttt{evidence/\allowbreak{}family-\allowbreak{}search/\allowbreak{}searchlog.md}) did not index the AustMS 2025 conference abstract booklet and therefore missed the December 2025 talk announcement by Primaskun, Duffy and Zhou~\cite{primaskun2025}, which was brought to our attention during review. That announcement reports a disproof of Conjecture~4 by a family of deeply critical oriented Cayley graphs of a non-abelian group of even order, without naming the group or orders; our work was carried out independently, and from the available abstract it cannot be determined whether their announced family coincides with, contains, or is distinct from our explicit order-$12$ graph $D_{12}$ and dicyclic family $G_k$ of orders $8k+4$. Paywalled full texts and rate-limited citation APIs were not reached.

With the admissible odd orders settled ($C_5$ at $n=5$ and odd $n\ge 9$ by~\cite[Theorem~3]{dpss2023}) and existence established for every $n\equiv 4\pmod 8$ with $n\ge\val{dc_order}$, two questions remain open: which even orders $n\ge 6$ with $n\not\equiv 4\pmod 8$ admit a deeply critical oriented clique, and whether $D_{12}=G_1$ is unique up to isomorphism at order $\val{dc_order}$ without symmetry assumptions (Section~\ref{sec:computation} settles uniqueness up to isomorphism among simultaneous-rotation-invariant two-layer oriented graphs). Lemma~\ref{lem:witness} gives a checkable certificate per arc for searches over other Cayley digraphs.

\ifdefined\hcsMarkTBLoaded\newpage\fi
\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data}

{\raggedright
The manuscript, \texttt{compute.py}, figures, claim ledgers, prior-work records and the Lean~4 library \texttt{Deeply\penalty5000{}Critical\penalty5000{}Oriented\penalty5000{}Clique}, with \texttt{Challenge.lean}, \texttt{Solution.lean} and \texttt{comparator.json}, are available at \url{https://mathdiscoveries.org/results/arxiv-2103-17140-deeply-critical-oriented-clique}. All \val{lean_claims} of \val{all_claims} tracked results are reproduced by the Lean library (\val{written_claims} written-only), and every computed quantity in the text is regenerated by \texttt{compute.py}. Generated and checked by AI systems. No human mathematician has yet refereed the proof.\par
}

\ifdefined\hcsMarkTBLoaded\else\ifdefined\needspace\needspace{12\baselineskip}\fi\fi
{\raggedright

}

\end{document}